\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}

\allowdisplaybreaks

\usepackage{mathtools,microtype}

\newcommand{\eps}{\varepsilon}

\newcommand{\arc}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\zd}[1]{\href{https://doi.org/10.5281/zenodo.#1}{doi:10.5281/zenodo.#1}}
\title[Minimum work for flexible GMRES]{Discrete inner solves for flexible GMRES: minimum work and approximation under hard residual bounds}
\subjclass[2020]{Primary 65F10, 65F08; Secondary 90C39, 68Q25}
\keywords{flexible GMRES, inexact preconditioning, adaptive tolerance, reduced basis, projected defect, dynamic programming}
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{2 January 2027}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Discrete inner solves for flexible GMRES: minimum work and approximation under hard residual bounds},pdfkeywords={flexible GMRES, inexact preconditioning, adaptive tolerance, reduced basis, projected defect, dynamic programming}}
\begin{document}
\begin{abstract}
We determine the minimax work of flexible GMRES when a solver chooses among finitely many certified inner operations at each step. For prescribed defect balls and prices the value is a scalar resource recursion, even against history-dependent policies. The rational decision problem is NP-complete for two choices per step. For a fixed number of cumulative checkpoints we give a polynomial approximation scheme for work that preserves every residual target and all stepwise safety caps. It uses a one-replacement inequality for the excess over the smallest attainable residual. For unrestricted checkpoints a fully polynomial scheme approximates work and cumulative targets, retaining hard safety. We also characterize the worst residual over a projected ellipsoidal defect certificate by one scalar multiplier. This allows an observed reduced-basis enclosure to be used before another transport sweep. The coefficient matrix may be nonsymmetric and the preconditioner may change nonlinearly at every step.
\end{abstract}
\maketitle
\section{The discrete work problem}
Consider flexible GMRES \cite{Saad} in one fixed inner product. Write $q_j$ for Arnoldi vectors, $z_j$ for the chosen preconditioned directions and $w_j=Az_j$. The residual $r_j$ minimizes the norm over the affine space with corrections in $\mathrm{span}(z_1,\ldots,z_j)$. A menu entry consists of a price $c>0$ and a radius $0<e<1$, certifying
\[
                         \|w_j-q_j\|\le e.
\]
The adversary may use any column in that ball. Prices can represent measured work for a fixed rank or number of inner iterations, or a deterministic charge for a requested precision. We allow different finite menus at the steps. First assume menus are fixed in advance, the horizon is $m$, $\dim\ge m+1$, and $A$ is invertible. In the algebraic game a solved system stops for free. Require
\begin{equation}\label{eq:req}
 s_j^2=\|r_j\|^2/\|r_{j-1}\|^2\le b_j<1,\qquad
 P_j=\|r_j\|^2/\|r_0\|^2\le R_j,\qquad 0<b_j,R_j\le1 .
\end{equation}
A bound $R_j=1$ is vacuous. We charge the largest total price over legal outputs. A failure to progress before convergence violates the contract.

\begin{thm}[Minimax menu recursion]\label{th:rec}
Start at $(t,P,C)=(0,1,0)$. At step $j$ extend each retained label by every menu entry using
\begin{equation}\label{eq:rec}
 t'=e^2/(1-t),\qquad P'=Pt',\qquad C'=C+c .
\end{equation}
Reject $t'>b_j$ or $P'>R_j$. At any step discard labels dominated in all three coordinates by another label, keeping one representative of a tie. The smallest final cost is the minimax cost even among adaptive policies. If the list empties no policy guarantees the contract. The same recursion from observed $(s_j^2,P_j)$ gives the optimal remaining guarantee at a live history with the indicated future menus.
\end{thm}
\begin{proof}
Project off the previous outputs by $\Pi$. In the first $j$ Arnoldi directions the unremoved subspace is the current residual line. Taking the phase of its unit vector $u$ suitably, $\Pi q_j=du$ with $d=\sqrt{1-s_{j-1}^2}$, $s_0=0$. Indeed the residual direction is in the plane of the preceding residual and the newest Arnoldi direction, and its overlap with the former unit residual has modulus $s_{j-1}$ by orthogonal projection. If $e\ge d$, cancellation is allowed. Otherwise the largest sine between $u$ and $\Pi w_j$ is $s=e/d$ by tangency to the radius-$e$ ball. It is attained at
\[
 d(1-s^2)u+ds\sqrt{1-s^2}\,q_{j+1}
\]
with a fresh orthogonal unit vector and the old output components of $q_j$ retained. This is the sharp angle step used in \cite[Theorem 6.1]{V}. The new residual ratio is this sine. A zero Arnoldi extension when $e<d$ gives convergence. Thus the adversary can realize every upper update successively against the policy, producing a feasible menu path if the policy succeeds. Conversely a fixed feasible path works against every output by monotonicity of \eqref{eq:rec}. The same monotonicity proves dominance and the conditional assertion.
\end{proof}

G\"uttel and Nyman \cite[Theorems 3.6, 3.9 and 4.1]{GN} give a sharp two-phase bound at constant tolerance. The logarithmic-price problem in \cite[Theorem 6.1]{V} permits a continuum of tolerances and a convex allocation. Finite menus produce a different optimization problem even at very small defects. Tang and Peng \cite[Section 3]{TP} derive defect bounds for adaptive reduced bases. Their Proposition 3.1 multiplies the previous flexible FOM norm by the defect. In the above plane the flexible FOM residual, when defined, has norm $\|r_{j-1}\|/d$: it is parallel to $q_j$ and has projection $r_{j-1}$ off the previous outputs. Thus both formulations use the same amplification. The following complexity bounds concern allocation after certification.

\subsection{Fast audits of a prescribed schedule}
For an unrestarted schedule put $H_0=H_1=1$ and $H_{j+1}=H_j-e_j^2H_{j-1}$. Along a safe path,
\[
 1-t_j=H_{j+1}/H_j,\qquad
 P_j=\frac{\prod_{i=1}^j e_i^2}{H_j} ,
\]
which follow by induction. The $H_j$ are leading principal determinants of the unit-diagonal tridiagonal matrix with off-diagonals $e_i$. Thus strict progress through step $j$ is equivalent to positive definiteness through order $j+1$. To audit many local replacements store products of the transfer matrices
$\left(\begin{smallmatrix}1&-e_i^2\\1&0\end{smallmatrix}\right)$
and products of $e_i^2$ on a balanced interval tree. A change and a specified prefix evaluation cost $O(\log m)$ arithmetic operations each. Safety of intermediate prefixes still requires their own checks.

\section{Computational complexity}
\begin{thm}[Two choices suffice for hardness]\label{th:hard}
With binary rational inputs the decision whether the guaranteed work is at most a given budget is NP-complete, even with $b_j=1/2$, only a final cumulative target and two entries per step.
\end{thm}
\begin{proof}
The determinant formula shows polynomial bit size for a guessed path, since the recurrence can be cleared by products of the squared denominators and the determinant expansion has at most exponentially many terms. Reduce from knapsack with positive integral item weights $w_i$, values $v_i$, capacity $W$ and target value $1\le V\le U=\sum v_i$. Take $Q=100(m+1)(U+1)^2$ and $\delta=1/Q$. Offer $(1,\delta)$ and $(1+w_i,\delta(1-v_i/Q))$. Set the budget to $m+W$. All $t_j\le2\delta^2$ by induction. For selected value $L$, the square root of the terminal squared guarantee divided by $\delta^m$ is between
\[
 1-L/Q\quad\text{and}\quad
 e^{-L/Q}(1-2/Q^2)^{-m/2}
 <1-L/Q+1/(2Q).
\]
Indeed the second factor is at most $1+4m/Q^2$ and $e^{-x}\le1-x+x^2/2$ for $x\ge0$. Use terminal target $\delta^{2m}(1-(V-1/2)/Q)^2$. The price and terminal tests are precisely the knapsack inequalities.
\end{proof}

\begin{thm}[Polynomial approximation with hard safety]\label{th:approx}
Let $0<\eps\le1$ be rational. In time polynomial in the input length and $1/\eps$ one can either certify infeasibility of the original contract or return a schedule with
\[
 t_j\le b_j,\qquad P_j\le(1+\eps)R_j,\qquad
 C_m\le(1+\eps)\mathrm{OPT}
\]
whenever the original contract is feasible. A returned schedule always meets the displayed residual bounds. Thus a run with targets $R_j/(1+\eps)$ returns a schedule meeting the original targets whenever this tightened problem is feasible, priced against the tightened optimum.
\end{thm}
\begin{proof}
Let $\gamma=1+\eps/(2m)$. Extend by \eqref{eq:rec}, keeping the full safety test and allowing $P_j\le\gamma^j R_j$. Group $C,P$ separately in geometric intervals $[\gamma^i,\gamma^{i+1})$ and in each pair of bins keep a label of smallest $t$, without rounding that state. For every original feasible prefix there is now a representative with no larger $t$ and other coordinates at most $\gamma^j$ times the corresponding ones. Indeed extension preserves the previous approximation by monotonicity and in-bin replacement loses at most another $\gamma$. This inductive assertion also proves the empty-list certificate. Since $\gamma^m\le1+\eps$, return the cheapest survivor.

Writing $e_*$ for the least radius, the product is between $e_*^{2m}$ and one. Costs lie between the least price and $m$ times the largest price. Hence only polynomially many bins occur. Their boundaries can be generated by rational multiplication. Each label represents an unrounded path of polynomial bit size by the preceding determinant calculation. In particular no separation of $b_j$ from one by an inverse polynomial is required.
\end{proof}

\section{Approximating work with no loss in the residual contract}
An arbitrarily small violation at the last step can force an expensive change of rank. The next algorithm prices the original contract. Write $q=\#\{j:R_j<1\}$ and let $L$ be the total number of menu entries.

\begin{thm}[Hard residual targets]\label{th:ptas}
For any rational $0<\eps\le1$, there is an algorithm that detects infeasibility or returns a schedule satisfying every inequality in \eqref{eq:req} with work at most $(1+\eps)\mathrm{OPT}$. Its running time is
\[
 (1+L)^{O(1+q/\eps)}\,\mathrm{poly}(\text{input length},1/\eps).
\]
The number of stepwise caps is unrestricted. If all prices are at most $\eps\mathrm{OPT}/(4\max(1,q))$, the algorithm needs just one polynomial run, without guessing prices or freezing decisions.
\end{thm}

In restricted shortest path, a classical goal is to approximate length while keeping a second additive resource within budget \cite{Has}. Here the amplified residual cost of one entry depends on the entire prefix, and comparability requires control of a second evolving state. The approximation is relative to the \emph{excess} over the best attainable residual. This quantity can vanish, in which case the algorithm keeps it zero. To see why the distinction matters, fix any restriction of the menus, for instance by fixing certain steps. Mark the smallest radius in every remaining menu by a star. Write $t_j^*,P_j^*$ for the path using all the stars. Monotonicity permits us to discard a restriction if this path fails.

\begin{lem}[One replacement per checkpoint]\label{lem:replace}
For any feasible restricted path and each $j$ there is a replacement of at most one of the first $j$ entries by its star such that
\[
         P_j^{\rm new}/P_j^*-1\le(1-1/j)(P_j/P_j^*-1).
\]
All stepwise ratios weakly decrease. The replacements found for different $j$ may be taken together.
\end{lem}
\begin{proof}
Set $x_i=\log e_i^2$. On the box from the stars to the chosen path every step is safe. Differentiating \eqref{eq:rec} gives
\[
 \frac{\partial\log P_j}{\partial x_i}
 =\sum_{\ell=i}^j\ \prod_{a=i}^{\ell-1}\frac{t_a}{1-t_a}.
\]
Each term is nondecreasing in every coordinate. The drop in $\log P_j$ on decreasing $x_i$ to $x_i^*$ is consequently largest before any other decreases. Telescoping over all $j$ replacements, the sum of their separate drops from the original path is at least $\log(P_j/P_j^*)$. Take one attaining the average or more. The resulting ratio to the star path is at most $(P_j/P_j^*)^{1-1/j}$. Use the tangent line at one and monotonicity for the union assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:ptas}]
Put $Q=\max(1,q)$. Enumerate a cutoff $\theta$ among the menu prices and zero, and at most $\lfloor4Q/\eps\rfloor$ steps together with one entry costing more than $\theta$ at each such step. Freeze those entries and remove prices above $\theta$ elsewhere. Skip empty menus. One restriction retains an optimum with $\theta\le \eps\mathrm{OPT}/(4Q)$, by freezing its entries exceeding the latter number and taking $\theta$ equal to the largest remaining price it uses, or zero if none remain. For $q=0$ one may simply run once without restrictions.

Within a restriction extend by \eqref{eq:rec} and test \eqref{eq:req} without relaxation. Keep a smallest-$t$ label in each pair of geometric bins for
\[
 C_j,\quad D_j=P_j/P_j^*-1,\qquad
 g_C=1+\eps/(4m),\quad g_D=1+1/(4m^2),
\]
respectively, with a separate bin for zero. No coordinate of a surviving label is changed. In the good restriction use Lemma~\ref{lem:replace} on the optimum for each cumulative checkpoint. The resulting comparison path, denoted by hats, costs at most $\mathrm{OPT}+q\theta$. For $q=0$ use the optimum itself.

After step $j$ there is a representative with $t_j\le\widehat t_j$, $C_j\le g_C^j\widehat C_j$ and $D_j\le g_D^j\widehat D_j$. To verify the induction, extend the preceding representative by the comparison entry. Safety follows from the ratio bound. The new excess is
\[
 D_j=(1+D_{j-1})\,t_j/t_j^*-1 .
\]
Since $1\le t_j/t_j^*\le\widehat t_j/t_j^*$, the previous multiplicative bound on excess is preserved. At a checkpoint, before binning, it follows that
\[
 D_j\le g_D^{j-1}(1-1/j)(P_j^{\rm opt}/P_j^*-1)
      \le P_j^{\rm opt}/P_j^*-1
\]
by $g_D^m\le e^{1/(4m)}$. Thus the extension passes the cumulative test too. Binning proves the induction. Taking the cheapest output over restrictions gives the assertion since $g_C^m(1+\eps/4)\le1+\eps$. The unrestricted run alone suffices under the stated small-price hypothesis.

The determinant calculation bounds the bit lengths of $P_j$ and $P_j^*$ polynomially. Subtraction after division shows that even the smallest positive excess needs only polynomially many negative bin indices. Rational comparisons against the geometric powers therefore suffice. The same argument applies to cost. Infeasibility can also be tested by the unrestricted star path alone.
\end{proof}

For example, two steps with radii $1/4$ or $1/8$, priced at one and two respectively, give terminal squares $1/240$ for two cheap steps, $1/960$ if only the second is upgraded and $1/1008$ if only the first is upgraded. With caps $1/2$ and terminal target $1/1000$, the two schedules of price three are separated by the contract. A bin on the residual alone can put them together. Keeping only the smaller final ratio would discard the feasible schedule. The excess argument makes the extra work needed for such a pruning decision explicit.

\section{Using a projected defect instead of its radius}
At a live history the accepted column matters only through its projection. A known center and anisotropic error can give a much less expensive decision than a scalar norm test.
\begin{thm}[Projected ellipsoid certificate]\label{th:ell}
Let the projected outputs for a candidate rank lie in $\mathcal E=\{g+Bz:\|z\|\le1\}$ with $g,B$ already projected off previous outputs. Suppose $u$ is the current unit residual. For $0\le b<1$ the whole enclosure guarantees squared contraction at most $b$ with progress if and only if $0\notin\mathcal E$ and for some scalar $\lambda\ge0$,
\[
 \begin{pmatrix}
 B^*Q_b B+\lambda I & B^* Q_b g\\
 g^* Q_b B & g^* Q_b g-\lambda
 \end{pmatrix}\succeq0,\qquad Q_b=uu^*-(1-b)I .
\]
The least safe $b$ is the sharp squared ratio over the enclosure. If no $b<1$ works the worst progress guarantee is zero. For a real parameter in a complex ambient space take real parts of the displayed quadratic form.
\end{thm}
\begin{proof}
First solve $Bz=-g$ by minimum norm to test cancellation. Otherwise the contraction inequality is $(g+Bz)^*Q_b(g+Bz)\ge0$. This is the one-ball S-lemma \cite{S}. For completeness minimize $z^*Hz+2\Re f^*z+c$ on the ball. There is a $\lambda\ge0$ with $H+\lambda I\succeq0$, $(H+\lambda I)z=-f$ and $\lambda(1-\|z\|^2)=0$. Indeed start at $\max(0,-\lambda_{\min}(H))$. If the equation is solvable there and the minimum-norm solution has length at most one, augment it in the nullspace when a positive multiplier requires unit length. Otherwise increase the multiplier until the continuous decreasing norm reaches one. Completing squares proves optimality and shows that nonnegativity at this minimizer is equivalent to the matrix test. Compactness gives attainment.
\end{proof}
The multiplier uses only a scalar secular equation. Bisection in $b$ thus needs no realization of the uncertain output. Projection can be decisive. If $g=du$ and the only perturbations are parallel to $u$ of norm at most $0.99d$, the step solves, while a centered norm certificate alone permits squared ratio $0.9801$.

\subsection{Transport preconditioning}
For a concrete specialization take the setting of Tang and Peng \cite[(33)--(45)]{TP}, including the existence of the auxiliary solution, invertibility of the reduced system, nonnegative angular weights summing to one and $\mathrm{sym}(L_i)\succeq\Sigma_t\succ0$. With their scalar-flux error denoted by $v$, the defect is $-v+y$ where $y=\sum\omega_i L_i^{-1}\Sigma_s v$. Set $h=\Sigma_t^{-1}\Sigma_s v/2$. If $\psi_i=L_i^{-1}\Sigma_s v$, then $\|\psi_i\|_{\Sigma_t}^2\le2\Re\langle\psi_i,\Sigma_t h\rangle$, so averaging gives $\|y-h\|_{\Sigma_t}\le\|h\|_{\Sigma_t}$. Theorem~\ref{th:ell} applies with
\[
 g=\Pi(q_j-v+h),\qquad B=\|h\|_{\Sigma_t}\Pi\Sigma_t^{-1/2}.
\]
This retains the enclosure in their Lemma 3.4 before their Theorem 3.5 bounds its defect norm by $\Delta_{j,\ell}$. Whenever that scalar bound divided by $d$ is below one, the projected test gives a ratio no larger: the norm estimate follows for every point of the ellipsoid by expanding the square and bounding $\|y-h\|^2$ by $\|h\|_{\Sigma_t}^2/s_\mu$ with $s_\mu\le\lambda_{\min}(\Sigma_t)$. Costs of projections and matrix solves must be counted, but these tests use no additional directional transport sweeps after the enclosure data are known. The certificate is sharp for the ellipsoid. A particular transport operator may realize a smaller set.

\begin{cor}[Adaptive rank choice with reserved future work]\label{cor:reserve}
Suppose each future step has a guaranteed menu of balls and prices, while the current menu offers projected enclosures with fixed prices. For each current option let $t'$ be the worst squared ratio in Theorem~\ref{th:ell}, using one for failure. Reject unsafe options. Minimize the current price plus the suffix value in Theorem~\ref{th:rec} from $(t',P t')$, assigning zero continuation cost on a guaranteed solve. This is the minimax price in the game with those current enclosures and future balls. Repeating with observed states and improved certificates never exceeds the initial reserved work if the previous fallback options or cheaper dominating ones remain available.
\end{cor}
\begin{proof}
The continuation value is nondecreasing in both state coordinates. The current worst angle is attainable in the enclosure game and subsequent balls can attain the worst path independently. Conversely the surviving continuation is feasible at every smaller realized state. Induct on the unpaid work, retaining any previously certified fallback path when a recomputation uses approximation.
\end{proof}
One may include a restart as an action before a step by replacing $t$ by zero and charging its price. The fresh first direction is then the normalized residual. With a prescribed limit on cycle length, store that length as an additional discrete state and compare labels only at equal lengths. The proofs of Theorems~\ref{th:rec} and \ref{th:approx} are unchanged since the adversary can choose a fresh direction at every step in the stipulated dimension. A zero restart surcharge adds no new price bin when charged together with a positive inner operation.

\subsection{A two-step allocation}
At both steps take radii $3/5$ and $1/5$ at prices one and three, with squared cap $1/2$. Two cheap solves fail since $9/16>1/2$. A cheap then expensive pair ends at $9/400$ in squared residual. The reverse order gives $3/200$. Thus for terminal target $1/50$ the latter is the unique minimum-work choice at cost four. For example, if the first expensive choice realizes squared ratio $1/100$, the second cheap choice gives terminal guarantee $(1/100)(9/25)/(99/100)=1/275$. The discrete optimization depends on order even when prices are constant across steps.


\begin{thebibliography}{9}
\bibitem{V} E. Ercan, Optimal inner tolerances and breakdown thresholds for flexible GMRES, \zd{25869648}.
\bibitem{GN} S. G\"uttel and L. Nyman, Flexible GMRES converges in two phases, \arc{2604.27971}.
\bibitem{Has} R. Hassin, Approximation schemes for the restricted shortest path problem, \emph{Math. Oper. Res.} \textbf{17} (1992), 36--42, \href{https://doi.org/10.1287/moor.17.1.36}{doi:10.1287/moor.17.1.36}.
\bibitem{S} I. P\'olik and T. Terlaky, A survey of the S-lemma, \emph{SIAM Rev.} \textbf{49} (2007), 371--418.
\bibitem{Saad} Y. Saad, A flexible inner-outer preconditioned GMRES algorithm, \emph{SIAM J. Sci. Comput.} \textbf{14} (1993), 461--469.
\bibitem{TP} N. Tang and Z. Peng, Analysis and adaptive construction of multispace reduced basis preconditioners for flexible Krylov methods, \arc{2612.50414}.
\end{thebibliography}
\end{document}